\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,tabularx}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\Tor}{Tor}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Localization of subspace arrangements]{Localization, Deletion and Derived Classification of Subspace Arrangements}
\author{Fangkai Cai}
\begin{document}
\begin{abstract}
Let $J$ be a set of $r\ge2$ fixed indices. The kernel complex of an arrangement of subspaces over a field $k$ is the \v{C}ech complex with the sum of the corresponding subspaces on each nonempty face. For any finite category $\mathcal J$, we localize $\mathcal J$-diagrams of arrangements on $J$ at maps inducing pointwise quasi-isomorphisms of kernel complexes. The resulting category is equivalent to the full subcategory of the bounded derived category of finite-dimensional $\mathcal J$-representations with cohomology in $[0,r-2]$. For an additional set $D$ of deletable indices and a specified subspace, we test both the original arrangement and its quotient on every subfamily retaining $J$. We obtain the same cohomological range for derived diagrams on $2^D\times\mathbf 2$. We also study simultaneous realization on commutative squares, construct arrangements for homotopy fibers and compute subfamily cohomology using multigraded derived tensor products of squarefree modules.
\end{abstract}
\maketitle

\section{The kernel complex and two localization theorems}\label{sec:main}

Fix a field $k$. We use finite-dimensional $k$-spaces for arrangements and their diagrams. The graded modules in Section~\ref{sec:koszul} have finite-dimensional homogeneous components. For a finite nonempty index set $I$, an arrangement $X=(G;(N_i)_{i\in I})$ consists of a space $G$ and a family of its subspaces. The observation map at $i$ is the quotient map $G\to G/N_i$. Its kernel is $N_i$. A face is a nonempty subset of $I$ (possibly $I$ itself). Write
\[
 N_\Sigma(S)=\sum_{i\in S}N_i,\quad N_\Sigma(\varnothing)=0,\quad N_\cap(S)=\bigcap_{i\in S}N_i,\qquad
 \mathcal N(S)=N_\Sigma(S)\quad(\varnothing\ne S\subseteq I).
\]
The kernel diagram $\mathcal N$ assigns to each inclusion $S\subseteq T$ of faces the inclusion $N_\Sigma(S)\hookrightarrow N_\Sigma(T)$.
Choose an ordering of $I$ and use the induced ordering on each subfamily when forming deletion projections. For a covariant diagram $\mathcal L$ on the nonempty faces, read each cochain component in increasing order and extend by alternation, with value zero on repeated indices. Define
\begin{equation}\label{eq:co}
 \begin{aligned}
 C_I^q(\mathcal L)&=\bigoplus_{S\subseteq I,\ |S|=q+1}\mathcal L(S)
                    \quad(q\ge0),\\
 (dx)_T&=\sum_{\nu=0}^{q+1}(-1)^\nu\rho_{T_\nu,T}(x_{T_\nu}),
\\
 T&=(t_0,\ldots,t_{q+1}),\qquad T_\nu=(t_0,\ldots,\widehat{t_\nu},\ldots,t_{q+1}).
 \end{aligned}
\end{equation}
Here $\rho$ denotes the structure maps, and the terms in negative degrees are zero. We call $C_I(X)=C_I^\bullet(\mathcal N)$ the kernel complex. Deleting indices induces the coordinate projection onto the remaining subfamily.
The kernel complex has the following \v{C}ech interpretation~\cite[Section~1]{GII}. Equip the poset of subspaces of $G$ with the topology of upward-closed sets and set
\[
 U_L=\{D':L\subseteq D'\le G\},\quad
 \mathcal U_I=(U_{N_i})_{i\in I},\quad X_I=\bigcup_{i\in I}U_{N_i}.
\]
For each open set $O\subseteq X_I$, define $\mathcal F_N(O)$ to consist of families $(x_L)_{L\in O}$ with $x_L\in L$ such that $x_L$ maps to $x_{L'}$ under inclusion whenever $L\subseteq L'$ in $O$; restriction discards components outside the smaller open set. Compatible local families glue uniquely componentwise: an open set containing $L$ also contains every $L'\supseteq L$ in $X_I$. Thus $\mathcal F_N$ is a sheaf, called the kernel sheaf. Since $\bigcap_{i\in S}U_{N_i}=U_{N_\Sigma(S)}$ has least element $N_\Sigma(S)$, taking the component of a section at this element gives
\[
 \check C^\bullet(\mathcal U_I,\mathcal F_N)\cong C_I(X).
\]
For $\varnothing\ne J\subseteq I$, deleting the indices in $I\setminus J$ replaces the cover by the subfamily covering $X_J$. Under the above isomorphism, restriction corresponds to
\[
 r_{I,J}:C_I(X)\longrightarrow C_J(X|_J),\qquad
 (x_S)_S\longmapsto(x_S)_{\varnothing\ne S\subseteq J}.
\]
The differential in each retained component depends only on its subfaces, so $r_{I,J}d=dr_{I,J}$. This isomorphism is for the specified cover, whereas the localization below inverts specified morphisms in the category of arrangements.
Let $J$ be the index set that is always retained, with $r=|J|\ge2$. Write $\mathsf S_J$ for the category of arrangements indexed by $J$ with $G=N_\Sigma(J)$, whose morphisms are linear maps $u:G\to G'$ satisfying $u(N_j)\subseteq N'_j$ for every $j\in J$. For a finite category $\mathcal J$, set
\[
 \mathsf V_{\mathcal J}=\operatorname{Fun}(\mathcal J,\mathrm{Vect}^{\rm fd}_k).
\]
Write $\mathsf D^{[a,b]}(\mathsf V_{\mathcal J})$ for the full subcategory of $\mathsf D^b(\mathsf V_{\mathcal J})$ consisting of objects with cohomology concentrated in $[a,b]$. We use ordinary categorical localization and call the morphisms designated for inversion weak equivalences. Our shift conventions are $M[s]^i=M^{i+s}$ and $d_{M[s]}=(-1)^s d_M$.

\begin{theorem}[Diagrams of arrangements with fixed indices]\label{thm:fixed}
Let $W_J$ be the class of morphisms in $\operatorname{Fun}(\mathcal J,\mathsf S_J)$ that induce pointwise quasi-isomorphisms on kernel complexes. For any finite category $\mathcal J$, taking kernel complexes pointwise induces an equivalence
\begin{equation}\label{eq:fixed}
 \operatorname{Fun}(\mathcal J,\mathsf S_J)[W_J^{-1}]
 \ \simeq\ \mathsf D^{[0,r-2]}(\mathsf V_{\mathcal J}).
\end{equation}
\end{theorem}

The right-hand side of~\eqref{eq:fixed} is a full subcategory of the derived category of diagram representations. Taking cohomology separately at each object loses the relations between different paths. Section~\ref{sec:square} computes the corresponding two-fold extensions on commutative squares. In~\cite{ExtPaper}, one inverts module maps inducing isomorphisms on every $\Ext_R^i(E,-)$ and asks which graded maps lift to the localization. Here the inverse construction must give, at each object, the facewise sums of a single family of subspaces, and all structure maps must preserve those subspaces.

Let $D$ be a finite set disjoint from $J$. The objects of $\mathsf X_{J,D}$ are
$X=(G,A,(N_i)_{i\in J\sqcup D})$, where $A\le G$ and the kernels need not span $G$. A morphism $X\to X'$ is a linear map $u:G\to G'$ with $u(A)\subseteq A'$ and $u(N_i)\subseteq N'_i$ for all $i\in J\sqcup D$. For each $S\subseteq D$, take the short exact sequence of diagrams on the nonempty faces of $J\cup S$
\begin{equation}\label{eq:triple}
 0\to\mathcal A\to\mathcal N\to\bar{\mathcal N}\to0,\qquad
 \mathcal A(L)=A\cap N_\Sigma(L),\quad \bar{\mathcal N}(L)=(A+N_\Sigma(L))/A .
\end{equation}
On each face, the two nonzero arrows in~\eqref{eq:triple} are inclusion and reduction modulo $A$, respectively; face inclusions induce the structure maps. Write $W$ for the class of morphisms that, for every $S$, induce quasi-isomorphisms on all three complexes. By the long exact sequence, for each $S$ it suffices to check any two of the three.

Write $\mathbf 2$ for the category with objects $0,1$ and one nonidentity arrow $0\to1$, and order the Boolean lattice $2^D$ by inclusion. Set
\[
 \mathcal B=2^D\times\mathbf 2,\qquad
 \mathsf E=\mathsf V_{\mathcal B},\qquad U=N_\Sigma(J).
\]
At $(T,e)\in\mathcal B$, define the $J$-indexed arrangement $(U_{T,e};(L_{T,e,j})_{j\in J})$ by
\begin{equation}\label{eq:Q}
 H_{T,e}=N_\Sigma(T)+eA,\quad U_{T,e}=U/(U\cap H_{T,e}),\qquad
 L_{T,e,j}=\im(N_j\to U_{T,e})\quad(j\in J).
\end{equation}
If $(T,e)\le(T',e')$, then $H_{T,e}\subseteq H_{T',e'}$, so the map
\[
 U_{T,e}\longrightarrow U_{T',e'},\qquad
 u+(U\cap H_{T,e})\longmapsto u+(U\cap H_{T',e'})
\]
is well defined and maps $L_{T,e,j}$ onto $L_{T',e',j}$. Composites of these maps are still induced by $1_U$, so the maps define the diagram of quotient arrangements $\mathcal Q X$. Set $\mathcal E_r X=C_J(\mathcal Q X)$ by applying $C_J$ objectwise to the diagram $\mathcal Q X$. Deletion maps project toward smaller index sets, whereas arrows in the quotient diagram pass to quotients by larger subspaces.

\begin{theorem}[Deletion and passage to quotients]\label{thm:quot}
For any $J,D$ as above, the functor in~\eqref{eq:Q} induces an equivalence
\begin{equation}\label{eq:quot}
 \mathcal E_r:\mathsf X_{J,D}[W^{-1}]
 \ \xrightarrow{\ \sim\ }\mathsf D^{[0,r-2]}(\mathsf E).
\end{equation}
If no subspace $A$ is part of the data and only the original kernel complex on each $J\cup S$ is tested, the conclusion still holds with $\mathcal B$ replaced by $2^D$.
\end{theorem}

In~\eqref{eq:quot}, all quotient spaces must come from actual subspaces of the same $G$. To achieve this, first make every structure arrow surjective on each fixed kernel without changing the quasi-isomorphism class of the kernel complex. Then realize all the quotient kernels simultaneously in the initial space. To compare different realizations, use the space of all decompositions rather than choosing a decomposition separately for each vector.

\paragraph{Use of AI}
The author used OpenAI's Codex to translate the manuscript into English,
review the mathematical arguments, revise the exposition, check references
and prepare the accompanying verification script.

\section{The inverse functor for fixed indices}\label{sec:fixed}

\begin{lemma}\label{lem:short}
Let $\mathsf Z_{a,b}$ denote the category of complexes in $\mathsf V_{\mathcal J}$ whose terms are zero outside $[a,b]$, and let $\mathrm{Qis}$ denote the class of quasi-isomorphisms. The inclusion induces an equivalence
\[
 \mathsf Z_{a,b}[\mathrm{Qis}^{-1}]
 \xrightarrow{\sim}\mathsf D^{[a,b]}(\mathsf V_{\mathcal J}) .
\]
\end{lemma}

\begin{proof}
On the category of all bounded complexes, define $S=\tau_{\le b}$ and $R=\tau_{\ge a}S$. The former takes closed cochains in degree $b$, and the latter quotients out by coboundaries in degree $a$. Both functors preserve quasi-isomorphisms, so $R$ induces a functor from the entire bounded derived category to the category on the left; see~\cite{Stacks}. On short complexes, $R$ is the identity, and the natural comparison maps
$B\leftarrow SB\to RB$ are both quasi-isomorphisms when the cohomology of $B$ is concentrated in $[a,b]$. Naturality also holds for the inverses of the arrows inverted in the localization, so the comparison applies to all morphisms in the localization.
\end{proof}

Let $X=(U;(L_j)_{j\in J})\in\mathsf S_J$. Write $\mathcal L(S)=L_\Sigma(S)=\sum_{j\in S}L_j$ and set
\[
 F=\bigoplus_{j\in J} L_j,\quad R=\ker(F\xrightarrow{\sum}U),\qquad
 F_S=\bigoplus_{j\in S}L_j,\quad R_S=R\cap F_S .
\]
Write $\mathcal R_X$ for the diagram $S\mapsto R_S$ and $\mathcal F_X$ for the diagram $S\mapsto F_S$, both with inclusions as structure maps, and set $\Phi X=C_J^\bullet(\mathcal R_X)$. All constructions are natural in morphisms of arrangements and will be applied objectwise to diagrams of shape $\mathcal J$.
Since each $L_j\to U$ is injective, $\Phi X$ belongs to $\mathsf Z_{1,r-1}$. Summing on each face gives
\begin{equation}\label{eq:outer}
 0\to\Phi X\xrightarrow{i}C_J^\bullet(\mathcal F_X)
       \xrightarrow{s} C_J(X)\to0 .
\end{equation}
The $j$-th direct summand of the middle term occurs only on faces containing $j$. On the $j$-th summand, choose $o\ne j$ and define the degree-lowering operator $H$ by $(Hx)_S=x_{oS}$ for inputs of positive degree and by $H=0$ on degree-zero inputs. For $S=(i_0,\ldots,i_q)$, we have
\[
 (Hdx)_S=(dx)_{oS}
 =x_S-\sum_{\nu=0}^q(-1)^\nu x_{o i_0\ldots\widehat{i_\nu}\ldots i_q}
 =x_S-(dHx)_S ,
\]
where in degree zero we use $x_o=0$. Thus the middle term is exact. We use $\Cone(i)^q=C_J^q(\mathcal F_X)\oplus(\Phi X)^{q+1}$ with differential $(e,b)\mapsto(de+ib,-db)$. There are natural quasi-isomorphisms
\begin{equation}\label{eq:cone}
 C_J(X)\xleftarrow{(e,b)\mapsto s(e)}\Cone(i)
 \xrightarrow{(e,b)\mapsto-b}(\Phi X)[1].
\end{equation}
Both arrows are degreewise surjective. Their kernels are, respectively, the cone of $1_{\Phi X}$ (using $i$ to identify $\ker s$ with $\Phi X$) and the middle term of~\eqref{eq:outer}. Thus $\Phi$ detects $W_J$, and $H^{r-1}C_J(X)=0$.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
For $Z\in\mathsf Z_{1,r-1}$, use the relation module of~\cite[Lemmas~3.1 and 3.2]{GII}. Specifically, for each ordered nonempty face $T$, take a copy of $Z^{|T|-1}$. Let the generators $E_T(u)$ alternate in the indices, and impose the following relations in the direct sum:
\begin{equation}\label{eq:gen}
 \sum_\nu(-1)^\nu E_{T_\nu}(u)=E_T(d_Z u),
 \qquad |T|\ge2,\quad u\in Z^{|T|-2}.
\end{equation}
Denote the resulting module by $M$, the submodule spanned by the generators with $T\subseteq S$ by $M_S$, and the corresponding diagram by $\mathcal M$. The cited lemmas give
\begin{equation}\label{eq:genprop}
 \begin{aligned}
 M_S&=\bigoplus_{o\in T\subseteq S}E_T(Z^{|T|-1})\qquad(o\in S),\\
 \lambda_Z:Z&\longrightarrow C_J^\bullet(\mathcal M),
       \qquad \lambda_Z(u)_T=E_T(u)\quad(|T|=\deg u+1).
 \end{aligned}
\end{equation}
The second line gives a natural quasi-isomorphism. The lemmas apply to $Z$ because at each object of $\mathcal J$ its terms are finite-dimensional and $Z^0=0$. The coordinates in the first line depend on $o$, but neither the generators nor $\lambda_Z$ depend on this choice. For any cochain map $g$, substitution into~\eqref{eq:gen} shows that $E_T(u)\mapsto E_T(gu)$ is well-defined and preserves composition, so the construction applies to the entire diagram.

Set
\[
 F'_j=M/M_{J\setminus\{j\}},\quad F'=\bigoplus_j F'_j,\quad
 \iota(m)=(m+M_{J\setminus\{j\}})_j .
\]
Fix $o\in S$ and use the same coordinates from~\eqref{eq:genprop} to take the intersection. Writing $F'_S=\bigoplus_{j\in S}F'_j\subseteq F'$, we obtain
\[
 \iota^{-1}(F'_S)=\bigcap_{j\notin S}M_{J\setminus\{j\}}=M_S .
\]
For each $j$, taking $S=\{j\}$ gives $\iota^{-1}(F'_j)=M_{\{j\}}=0$. This forces $\ker\iota=0$ and $F'_j\cap\iota(M)=0$. Define
\begin{equation}\label{eq:inverse}
 \Psi Z=(F'/\iota(M);(L'_j)_j),\qquad L'_j=\im(F'_j\to F'/\iota(M)).
\end{equation}
By $F'_j\simeq L'_j$, the relations of the new arrangement on $S$ are exactly $\iota(M_S)$. This gives a natural quasi-isomorphism $\lambda_Z:Z\to\Phi\Psi Z$. Since $\Phi$ detects $W_J$, $\Psi$ sends quasi-isomorphisms to $W_J$.

In the other direction, take $Z=\Phi X$. For a cochain $u\in Z^{|T|-1}=(\Phi X)^{|T|-1}$ with face component $u_T$, define
\[
 e:M\longrightarrow R,\qquad e(E_T(u))=u_T .
\]
Evaluating the left-hand side of~\eqref{eq:gen} gives $(d_Zu)_T$, so $e$ is well-defined and $e(M_S)\subseteq R_S$. Projection onto coordinate $j$ annihilates $e(M_{J\setminus\{j\}})$ and therefore induces $e_j:F'_j\to L_j$. Since $(\bigoplus_j e_j)\iota=(R\hookrightarrow F)\circ e$, we obtain a natural morphism of arrangements
\[
 \varepsilon_X:\Psi\Phi X\to X,\qquad
 F'/\iota(M)\longrightarrow F/R=U .
\]
On each face, we first insert $E_T(u)$ and then recover $u_T$. In other words,
$\Phi(\varepsilon_X)\lambda_{\Phi X}=1_{\Phi X}$. Thus $\varepsilon_X\in W_J$. After localization, the natural comparisons in the two directions give mutually inverse equivalences. Finally,~\eqref{eq:cone}, the shift $[1]$, and Lemma~\ref{lem:short} give~\eqref{eq:fixed}.
\end{proof}

For example, given a derived morphism $\alpha:C_J(X)\to C_J(Y)$, use~\eqref{eq:cone} and shift by $[-1]$ to obtain a derived morphism $\Phi X\to\Phi Y$. Apply the truncation in Lemma~\ref{lem:short} to a string of arrows representing this morphism, and denote the resulting morphism in the localization by $\alpha'$. Its preimage on the arrangement side is
\[
 X\xrightarrow{\varepsilon_X^{-1}}\Psi\Phi X
 \xrightarrow{\Psi(\alpha')}\Psi\Phi Y\xrightarrow{\varepsilon_Y}Y .
\]

If the condition $U=\sum_jL_j$ is dropped, the natural inclusion after restricting to $\sum_jL_j$ induces the identity on every nonempty face, so the localization is unchanged.

\begin{example}\label{ex:small}
When $r=2$, the kernel complex is $L_1\oplus L_2\to L_1+L_2$ with map $(u,v)\mapsto v-u$, and the equivalence~\eqref{eq:fixed} is given by $L_1\cap L_2$. Take $r=3$ and an index category with a single object and only its identity morphism. To reconstruct $k[0]$, take $Z=k[-1]$ and write $a=E_{12}(1)$ and $b=E_{13}(1)$. Since $E_{23}(1)=b-a$, we have, in the three quotient coordinates,
\[
 \iota(sa+tb)=(s+t,s,t),\qquad
 F'/\iota(M)\xrightarrow{\sim} k,\quad [(x,y,z)]\mapsto x-y-z .
\]
All three kernels are $k$. To reconstruct $k[-1]$, take $Z=k[-2]$. Then $E_{123}(1)$ is the only generator, the resulting space is $k^3/k(1,1,1)$, and the three kernels are the images of the coordinate axes. The terms of the complex have dimensions $3,6,2$, and its only nonzero cohomology is one-dimensional in degree one.
\end{example}

\section{Deletion complexes and reconstruction of quotient diagrams}\label{sec:cube}

Use an additional index $\alpha$ for $A$ and write $N_\alpha=A$. Then
$2^{D\sqcup\{\alpha\}}\simeq2^D\times\mathbf 2$. For a finite set $B$ of deletable indices disjoint from $J$, a single-layer arrangement is an arrangement on $J\sqcup B$ with no spanning condition on its ambient space; its morphisms are linear maps preserving each indexed kernel. We first prove the result for these arrangements, and then use $B=D\sqcup\{\alpha\}$ to handle passage to the quotient. For $T\subseteq B$, set
\[
 U_T=U/(U\cap N_\Sigma(T)),\qquad L_{T,j}=\im(N_j\to U_T),\qquad
 M_T=C_J(U_T;(L_{T,j})_j).
\]
This gives a quotient diagram $M$ whose maps follow inclusions, in the direction opposite to the deletion projections.

\begin{lemma}\label{lem:tot}
Fix an ordering of $B$ and place its indices before those of $J$. For every $S\subseteq B$, there is a natural quasi-isomorphism compatible with arrangement morphisms and deletion projections:
\begin{equation}\label{eq:tot}
 C_{J\cup S}(X)\longrightarrow\mathcal T_S(M),\qquad
 \mathcal T_S(M)^q=\bigoplus_{T\subseteq S}M_T^{q-|T|}.
\end{equation}
For $x\in M_T^j$, if $\nu_T(i)=|\{a\in T:a<i\}|$, the total differential is
\begin{equation}\label{eq:tdiff}
 d x=(-1)^{|T|}d_{M_T}x+
 \sum_{i\in S\setminus T}(-1)^{\nu_T(i)}\rho_{T,T\cup\{i\}}x .
\end{equation}
A morphism induces a quasi-isomorphism on the left for every $S\subseteq B$ if and only if it induces a quasi-isomorphism on each $M_T$.
\end{lemma}

\begin{proof}
Group the summands by the set $T$ of deletable indices in the face. On the face $T\cup L$, with $L\subseteq J$, take $N_\Sigma(T)+N_\Sigma(L)$ modulo $N_\Sigma(T)$. When $L=\varnothing$, send the summand to zero; otherwise, the quotient gives the $M_T$ component indexed by $L$. Omitting a fixed index in the alternating differential introduces an extra sign factor of $(-1)^{|T|}$, and omitting a deletable index gives the second term of~\eqref{eq:tdiff}. If $L=\varnothing$, the component at $T$ maps to zero in the quotient for every face containing $T$. This gives a degreewise surjective cochain map. In~\eqref{eq:tdiff}, adding two distinct indices in the two possible orders gives terms with opposite signs, and the mixed terms cancel because the parity of $|T|$ changes.

Filter the kernel by $|T|\ge l$. For each nonempty $T$, the associated graded summand is the augmented constant complex on $J$ with value $N_\Sigma(T)$, shifted by $[-|T|]$, with the face $T$ itself supplying the augmentation term. Inserting a vertex of $J$ gives a contraction, and for $T=\varnothing$ the kernel is zero. Hence the kernel is exact. Deletion down to $S'$ discards only the summands with $T\not\subseteq S'$.

The same filtration shows that quasi-isomorphisms on each $M_T$ induce quasi-isomorphisms on all the total complexes. Conversely, induct on $|S|$, with the case $S=\varnothing$ immediate. The short exact sequence
\[
 0\to M_S[-|S|]\to\mathcal T_S(M)
 \to\mathcal T_S(M)/M_S[-|S|]\to0
\]
and comparison of the filtrations of the quotient complexes by proper subsets give a quasi-isomorphism on $M_S$.
\end{proof}

For the original kernels and the kernels on the quotient in~\eqref{eq:triple}, apply Lemma~\ref{lem:tot} separately to see that a morphism belongs to $W$ if and only if it induces a quasi-isomorphism at every position in~\eqref{eq:Q}. Let $\mathsf Q_B$ denote the full subcategory of $\operatorname{Fun}(2^B,\mathsf S_J)$ consisting of diagrams whose structure arrows are surjective on each $L_j$. Morphisms between diagrams need not be surjective.

\begin{proposition}\label{prop:real}
Taking the quotient diagram of a single-layer arrangement defines a functor to $\mathsf Q_B$. This functor is an equivalence after localizing the two categories at their respective classes of quasi-isomorphisms from Lemma~\ref{lem:tot}.
\end{proposition}

\begin{proof}
Take $Y\in\mathsf Q_B$ and write $(U;(L_j)_j)$ for its value at $\varnothing$. All maps $U\to U_T$ are surjective because the $L_{T,j}$ generate $U_T$. Write
\[
 B_T=\ker(U\to U_T),\qquad
 B_\varnothing=0,\qquad B_T\le B_{T'}\quad(T\subseteq T').
\]
Each $U_T$ is canonically identified with $U/B_T$, and the fixed kernels are the images of the $L_j$. The structure maps are uniquely determined by the surjections from the initial position. A diagram morphism is equivalent to a map at the initial position that preserves every $L_j$ and all $B_T$.

For $\varnothing\ne T\subseteq B$, choose a surjection $b_T:P_T\to B_T$. For each $i\in T$, take a separate copy $P_{T,i}$ and set
\[
 F_i=\bigoplus_{T\ni i}P_{T,i},\qquad F=\bigoplus_{i\in B} F_i.
\]
For $v\in P_T$, write $\Delta_Tv\in F$ for the vector with entry $v$ in each copy $P_{T,i}$ for $i\in T$ and zero in all other coordinates. Define
\begin{equation}\label{eq:real}
 G=(U\oplus F)\Big/
 \left\{\left(\sum_T b_Tv_T,-\sum_T\Delta_Tv_T\right):v_T\in P_T\right\}.
\end{equation}
Since the copies are independent, $\sum_T\Delta_Tv_T=0$ forces $v_T=0$ for all the summands, so $U\hookrightarrow G$. Take $N_j=L_j$ and $N_i=\im(F_i\to G)$ for $j\in J,i\in B$, respectively. For $S\subseteq B$, we have
\begin{equation}\label{eq:support}
 \begin{aligned}
 u\in U\cap N_\Sigma(S)
 &\ \Longleftrightarrow\
 u=\sum_T b_Tv_T,\quad \sum_T\Delta_Tv_T\in\bigoplus_{i\in S} F_i
 \quad\text{for some tuple }(v_T),\\
 U\cap N_\Sigma(S)&=\sum_{\varnothing\ne T\subseteq S}B_T=B_S .
 \end{aligned}
\end{equation}
Indeed, if $T\not\subseteq S$, choose $i\in T\setminus S$; the $P_{T,i}$ coordinate forces $v_T=0$. Taking $P_T=B_T$ and $b_T=1$ gives a functor $\mathcal R$ satisfying $\mathcal Q\mathcal R\simeq1$.

Starting from the original arrangement $X$, we have $B_T=U\cap N_\Sigma(T)$. To avoid choosing noncanonical decompositions, take instead
\[
 P_T(X)=\left\{(u,(x_i)_{i\in T})\in U\oplus\bigoplus_{i\in T}N_i:
                         u=\sum_{i\in T}x_i\right\},
 \qquad b_T(u,(x_i))=u .
\]
Equation~\eqref{eq:real} gives a functor $\mathcal P$. There are natural comparison maps
\[
 \mathcal R\mathcal Q X\ \longleftarrow\ \mathcal P X\
 \longrightarrow\ X .
\]
On $P_{T,i}$, the left arrow sends $(u,(x_j)_{j\in T})$ to $u$ in the corresponding copy of $B_T$, while the right arrow sends it to $x_i\in N_i$; on $U$, both arrows use the given inclusions into their respective targets. The right arrow sends each relation to $u-\sum_i x_i=0$. By~\eqref{eq:support}, both arrows induce the identity on each $U/B_S$. Hence both comparison maps are weak equivalences, and $\mathcal R$ sends pointwise weak equivalences of diagrams to weak equivalences of arrangements. The universal property of localization gives the equivalence.
\end{proof}

\begin{lemma}\label{lem:surj}
The inclusion of the full subcategory $\mathsf Q_B$ into the category of all $2^B$-shaped diagrams of arrangements becomes an equivalence after pointwise localization.
\end{lemma}

\begin{proof}
For any diagram $Y$, at $b\in2^B$ set
\begin{equation}\label{eq:hat}
 \widehat U_b=U_b\oplus
    \bigoplus_{c\not\le b}\bigoplus_{j\in J}L_{c,j},
 \qquad
 \widehat L_{b,j}=L_{b,j}\oplus\bigoplus_{c\not\le b} L_{c,j}.
\end{equation}
Along $b\le b'$, use the original structure arrows on the original summands. An added $(c,j)$ summand maps by the identity to the corresponding copy if $c\not\le b'$, and otherwise maps into the original summand along $c\to b'$. This rule respects composition because once a copy maps into an original summand, all subsequent maps follow the original diagram. If $b<b'$, then for each $j\in J$ the copy indexed by $(b',j)$ maps onto $L_{b',j}$ in the original part of the target, and every added target copy is hit by its corresponding source copy. Thus the arrows are surjective on each kernel.

On kernel complexes, the cokernel of the natural inclusion $Y\to\widehat Y$ is a sum of constant summands supported on faces containing the corresponding fixed index $j$. The contraction after~\eqref{eq:outer} shows that the cokernel is exact. Construction~\eqref{eq:hat} acts on diagram morphisms copy by copy and preserves weak equivalences by naturality and the two-out-of-three property for quasi-isomorphisms. On restriction to $\mathsf Q_B$, the same comparison remains a morphism in that subcategory, giving an inverse functor after localization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quot}]
If no $A$ is specified, take $B=D$ and apply Proposition~\ref{prop:real}, Lemma~\ref{lem:surj}, and Theorem~\ref{thm:fixed} in that order. If $A$ is specified, use it as the kernel indexed by $\alpha$. The original category of arrangements is then isomorphic to the single-layer category with set of deletable indices $D\sqcup\{\alpha\}$, and the quotient diagram is exactly~\eqref{eq:Q}. Lemma~\ref{lem:tot} shows that both kinds of weak equivalence are detected pointwise by the same quotient diagram. Thus the same composite gives the desired equivalence. Explicitly, for a derived diagram $Z$ with cohomology concentrated in $[0,r-2]$, take a bounded complex representing $Z[-1]$, truncate it to obtain a short representative, and proceed as follows:
\[
 Z[-1]\ \longmapsto\ \tau_{\ge1}\tau_{\le r-1}(Z[-1])
 \ \xrightarrow{\ \Psi\ }\ Y
 \ \longmapsto\ \widehat Y\ \longmapsto\ \mathcal R\widehat Y .
\]
In the last step, take $N_\alpha$ as $A$ to recover the arrangement with its specified subspace for passage to the quotient.
\end{proof}

\begin{corollary}\label{cor:height}
Let a nonzero bounded derived diagram in the target of the classification theorem be given, with lowest and highest nonzero cohomological degrees $l,h$, respectively. Consider realizations in the range $r\ge2$ of that theorem. If $l\ge0$ and no shift is made, at least $h+2$ fixed indices are needed to realize it, and this bound is attained. If an overall shift is allowed, the minimum is $h-l+2$. Both cases require at least two fixed indices.
\end{corollary}
\begin{proof}
Equation~\eqref{eq:cone} gives $h\le r-2$. Taking $r=h+2$ and applying Theorem~\ref{thm:quot} attains equality. If a shift is allowed, first apply $[l]$.
\end{proof}

\begin{corollary}\label{cor:kappa}
For $r=2$, the localization is equivalent to $\mathsf E$. For $r=3$, objects with specified isomorphisms $H^0Z\simeq M$ and $H^1Z\simeq N$ are classified, up to isomorphisms preserving the specified isomorphisms, by
$\kappa\in\Ext^2_{\mathsf E}(N,M)$. If the specified isomorphisms are forgotten, take
orbits under $\operatorname{Aut}(M)\times\operatorname{Aut}(N)$.
\end{corollary}
\begin{proof}
The first assertion follows from Lemma~\ref{lem:short}. For the second, use the truncation triangle
\[
 M\to Z\to N[-1]\xrightarrow{\kappa}M[1].
\]
An isomorphism preserving the specified cohomology isomorphisms preserves $\kappa$. Conversely, if the last arrows agree, rotate the triangles and extend the identity maps on the two ends to a morphism of triangles. The middle map induces the identity in both cohomological degrees. Any $\kappa$ can be completed to such a triangle, and Theorem~\ref{thm:quot} supplies a realization. Postcomposing the two specified isomorphisms with $a\in\operatorname{Aut}(M)$ and $b\in\operatorname{Aut}(N)$, respectively, replaces $\kappa$ by $a[1]\kappa(b[-1])^{-1}$.
\end{proof}

\begin{example}
For $r=2,D=\varnothing$, the quotient map can induce any map $f:X\to Y$ on the intersection of the two kernels. Take
\[
 G=X\oplus Y\oplus Y,\quad N_1=X\oplus Y\oplus0,\quad
 N_2=X\oplus0\oplus Y,\quad A=\ker\bigl((x,y,z)\mapsto f(x)+y+z\bigr).
\]
Both kernels map onto $Y$ in the quotient, while their original intersection is $X$, so the arrow on the intersection is $f$.
\end{example}

\begin{example}\label{ex:invisible}
Let $H=\{x\in k^3:\sum_i x_i=0\}$ and $P_i=\{x_i=0\}$. Take $r=3$ and $D=\varnothing$. The inclusion gives
\[
 (H,H,(H\cap P_i)_i)\ \longrightarrow\ (k^3,H,(P_i)_i).
\]
The original kernel complex on the left is isomorphic to the complex of three distinct lines, and the complex on the quotient is zero. The original kernel complex on the right decomposes by coordinates. The $i$-th component occurs precisely on faces containing some $j\ne i$, and inserting $i$ gives a contraction. The diagram on the quotient on the right is constant with value $k$. Thus the morphism is zero as a derived morphism at each endpoint of the arrow.

However, the diagrams of intersections in~\eqref{eq:triple} are the same on both sides, and the morphism induces the identity on their first cohomology $k$. For a degreewise surjection $E\to B$, the inclusion of the kernel into $\Cone(E\to B)[-1]$ is a quasi-isomorphism because its cokernel is a shift of the cone of the identity map. This homotopy fiber construction sends strictly commutative squares whose endpoint maps are quasi-isomorphisms to quasi-isomorphisms, so it factors through the localization of the category of arrow diagrams. This detects the nonvanishing of the original morphism.
\end{example}

\section{Index maps and deletion fibers}\label{sec:delete}

The cochain computations in this section also hold for abelian groups. Let $X=(G;(N_i)_{i\in I})$ and $Y=(H;(M_j)_{j\in J})$. Suppose a homomorphism $\phi:G\to H$ and an index map $u:J\to I$ satisfy
\[
 \phi(N_{u(j)})\subseteq M_j\qquad(j\in J).
\]
Then $(\phi,u)$ induces $g+N_{u(j)}\mapsto\phi(g)+M_j$ on each quotient. Composition is given by $(\psi,v)(\phi,u)=(\psi\phi,uv)$. On alternating cochains, set
\[
 (F_{\phi,u}c)_{j_0\ldots j_q}=
 \phi(c_{u(j_0)\ldots u(j_q)}).
\]
Each component lies in the sum of the specified kernels. Alternating omission of entries commutes with substitution of indices, with pairwise cancellation at repeated indices. Composing the homomorphisms and substituting the index maps successively gives the second identity below:
\[
 d_Y F_{\phi,u}=F_{\phi,u}d_X,\qquad
 F_{\psi,v}F_{\phi,u}=F_{\psi\phi,uv}.
\]

\begin{proposition}\label{prop:prism}
For fixed $\phi$, any two admissible index maps $u,v$ induce homotopic cochain maps. If $\phi(A)\subseteq A'$, the same conclusion holds for the intersections and quotients in~\eqref{eq:triple}, and the connecting homomorphism is natural.
\end{proposition}
\begin{proof}
For increasing target tuples, write $u_i=u(j_i),v_i=v(j_i)$ and, for $q>0$, set
\[
 (Hc)_{j_0\ldots j_{q-1}}=
 \sum_{a=0}^{q-1}(-1)^a
 \phi(c_{u_0\ldots u_a v_a\ldots v_{q-1}}),
 \qquad H|_{C^0}=0.
\]
For each $b$, the inclusion condition sends the source kernel indexed by $u_b$ or $v_b$ into $M_{j_b}$, so every summand lies in the coefficient group for the target face. Expanding $Hd+dH$, omitting $u_b$ with $b<a$ gives two terms with signs $(-1)^{a+b}$ and $(-1)^{a+b-1}$, while omitting $v_b$ with $b>a$ gives signs $(-1)^{a+b+1}$ and $(-1)^{a+b}$. Among the remaining terms, the internal terms cancel in adjacent pairs, leaving the all-$v$ term with positive sign and the all-$u$ term with negative sign. Thus
\[
 dH+Hd=F_{\phi,v}-F_{\phi,u}.
\]
These formulas are compatible with restriction to the intersection diagrams for $A$ and $A'$ and with passage to the quotient diagrams in $G/A$ and $H/A'$. Let $p$ be the cochain projection to the source quotient complex. Write $\bar\phi_*$ for the map on quotient cohomology induced by $G/A\to H/A'$ with index map $u$, and $\phi_*$ for the map on the cohomology of the intersection complexes induced by $\phi$ with the same index map. If $x$ is a quotient cocycle and $py=x$, then $dF_{\phi,u}y=F_{\phi,u}dy$, so
$\delta^Y_q\bar\phi_*=\phi_*\delta^X_q$.
\end{proof}

For example, let $G=H=k^2$ and $N_1=ke_1,N_2=ke_2$, let the target have just one kernel $M_j=G$, and take $\phi=1$. For the choices $u(j)=1,v(j)=2$, the degree-zero cochain $(a,b)$ maps to $a,b$, respectively, and $b-a=H d(a,b)$. Thus we can forget $u$ and still take values in the homotopy category of complexes.

In particular, if $N_i\subseteq N_l$ and $i\ne l$, deletion of $l$ has a section that uses $i$ as the input index for $l$ and leaves the other indices unchanged. The composite in the other order is homotopic to the identity by Proposition~\ref{prop:prism}. Thus, for a finite family of subgroups, keeping one copy of each minimal kernel does not change cohomology. If equivariance with respect to an action is required, this choice of representatives may not be possible. For two families of normal subgroups of a common ambient group $G$, set $U_N=\{L\trianglelefteq G:N\subseteq L\}$. Then
\[
 \exists u\ \forall j\quad N_{u(j)}\subseteq M_j
 \quad\Longleftrightarrow\quad \bigcup_j U_{M_j}\subseteq\bigcup_i U_{N_i}.
\]
For the converse, it suffices to take $L=M_j$.

\subsection{Deletion projections and homotopy fibers in several directions}

For any diagram on faces $\mathcal D$, the deletion projection $r:C_I(\mathcal D)\to C_J(\mathcal D)$ is degreewise surjective. Given $x\in Z^q C_J(\mathcal D)$ and a termwise extension $\widetilde x$, the connecting homomorphism of the short exact sequence gives
\[
 \partial[x]=[d\widetilde x]\in H^{q+1}(\ker r),\qquad
 \partial[x]=0\ \Longleftrightarrow\
 \exists y\in(\ker r)^q,\quad d(\widetilde x-y)=0 .
\]
Thus vanishing of the class gives a cocycle extension whose restriction is exactly $x$.

Let $I=J\sqcup T$, requiring only $J\ne\varnothing$, and order the indices in $T$ before those in $J$. Write $p_T:G\to G/N_\Sigma(T)$, $\mathcal L_T(V)=p_T(N_\Sigma(V))$, for $\varnothing\ne V\subseteq J$. Taking homotopy fibers of the deletion cube $(C_{J\cup S}(X))_{S\subseteq T}$ successively in each direction gives its total homotopy fiber.

\begin{proposition}\label{prop:fiber}
If $l=|T|\ge1$, the total homotopy fiber is represented by the following complex, with a natural quasi-isomorphism
\begin{equation}\label{eq:multi}
 L_T^q=\bigoplus_{\substack{T\subseteq S\subseteq I\\|S|=q+1}} N_\Sigma(S),
 \qquad L_T^\bullet\longrightarrow C_J^\bullet(\mathcal L_T)[-l].
\end{equation}
\end{proposition}

\begin{proof}
Each deletion map is degreewise surjective, and after taking kernels the remaining deletion maps are still coordinate projections. The kernel is naturally quasi-isomorphic to the homotopy fiber, so taking kernels one direction at a time gives $L_T$. On a face $T\cup V$, project to $G/N_\Sigma(T)$, sending $T$ itself to zero. All terms obtained by deleting an index in $T$ vanish, and the remaining differential is $(-1)^l d_J$. The kernel is the augmented complex with constant value $N_\Sigma(T)$, shifted by $[-l]$, and can be contracted by inserting any vertex of $J$.
\end{proof}

Take $T=\{i\}$ and write $p_i=p_{\{i\}}$ and $\mathcal L_i=\mathcal L_{\{i\}}$. For each nonempty $S\subseteq I$, write $H_S^q=H^q C_S(X|_S)$ and $H^q(\mathcal L_i)=H^q C_J(\mathcal L_i)$. The short exact sequence for the deletion projection gives
\begin{equation}\label{eq:delete}
 \cdots\to H_I^q\to H_J^q\xrightarrow{p_{i*}}H^q(\mathcal L_i)
 \xrightarrow{\iota_q}H_I^{q+1}\to H_J^{q+1}\to\cdots .
\end{equation}
Here $\iota_q$ is the inverse of the isomorphism $H^{q+1}(L_{\{i\}})\simeq H^q(\mathcal L_i)$ from~\eqref{eq:multi}, followed by the map induced by the inclusion $L_{\{i\}}\hookrightarrow C_I(X)$. To identify $p_{i*}$, extend a cocycle by zero on faces containing $i$; the only term of the differential at $(i,j_0,\ldots,j_q)$ is the one obtained by deleting the first entry, and the projection is exactly $p_i$. In particular,
\[
 \ker(H_I^1\to H_J^1)\simeq
 D_i=\frac{\bigcap_{j\in J}p_i(N_j)}
             {p_i(N_\cap(J))} .
\]
Under the difference cochain convention of~\cite[Eq.~(5.1)]{GI}, for $t\in\bigcap_{j\in J}p_i(N_j)=H^0(\mathcal L_i)$, the class $\iota_0(t)$ is represented by the difference cochain of the tuple with value $-t$ at $i$ and zero elsewhere. A tuple $a=(g_j+N_j)_{j\in J}$ is pairwise compatible if each pair of its entries has a common representative in $G$. Let $K^{(2)}$ be the group of such tuples and let $K$ be the image of the joint map $G\to\prod_{j\in J}G/N_j$, $g\mapsto(g+N_j)_{j\in J}$. For $a\in K^{(2)}$, write $\omega(a)=[(g_l-g_j)_{j<l}]$ for the value of the isomorphism in~\cite[Eq.~(5.1)]{GI} at $[a]\in K^{(2)}/K$. The set of all compatible completing values is
\[
 \bigcap_{j\in J}\bigl(p_i(g_j)+p_i(N_j)\bigr).
\]
This intersection is nonempty if and only if $p_{i*}\omega(a)=0$, since the projected difference cochain is exactly $(p_i(g_l-g_j))_{j<l}$. When a completion exists, the set of all completing values is a coset of $\bigcap_jp_i(N_j)$.

\begin{example}
For the observations $x,y,x+y$ on $k^2$, write $a,b,c$ for their respective values. For fixed $a,b$, any $c$ gives a pairwise compatible tuple, and $D_3=k$. If the identity quotient map is added, the fourth kernel is zero, and in~\eqref{eq:delete} we have $p_{4*}=1$. A completing value exists exactly when $c=a+b$ and is then unique. On the other hand, for $T=\{1,2\}$ we have $N_\Sigma(T)=k^2$, so $H^1(L_T)=0$, whereas
\[
 \ker(H_I^1\to H_{\{2,3\}}^1)\cap
 \ker(H_I^1\to H_{\{1,3\}}^1)=H_I^1=k
 \quad(I=\{1,2,3\}).
\]
More generally, for $n\ge3$, take $G=\ker(k^n\xrightarrow{\sum}k)$ and the coordinate maps. For any proper subfamily, one missing coordinate can be chosen to make the sum zero, but the degree-one obstruction for the full index set is $k^n/G\simeq k$, given by the sum of the coordinates.
\end{example}

In the periodic decomposition example in~\cite[Proposition~6.1]{GII}, restricting the relation diagram to $J$ leaves the face coordinates in~\eqref{eq:genprop} unchanged. By the same formula, the restricted cochain complex is quasi-isomorphic to the original short complex with all terms above degree $|J|-1$ set to zero. Suppose $D_0=k[\epsilon]/(\epsilon^2)$ and $\operatorname{char}k=2$. Write $d+1$ for the highest nonzero degree of the original short complex. Its terms in degrees $1,\ldots,d+1$ are all $D_0$, with differential given by multiplication by $\epsilon$ between these terms. Write $\mathcal A$ for the relation diagram in this example and set $l=\min\{|J|-1,d+1\}$. The cohomology of the restricted complex is
\[
 H^q C_J(\mathcal A)=
 \begin{cases}
 D_0,&l=q=1,\\
 \epsilon D_0,&l\ge2,\ q=1,\\
 D_0/\epsilon D_0,&l\ge2,\ q=l,\\
 0,&\text{otherwise}.
 \end{cases}
\]
More explicitly, if the original short complex has a nonzero degree-two term, on $J=\{1,2,3\}$ take coordinates indexed by the faces containing vertex $1$, namely $12,13,123$. Since
$E_{23}(u)=E_{12}(u)+E_{13}(u)+E_{123}(\epsilon u)$,
the only possibly nonzero differential, with source coordinates on $12,13,23$ and target coordinates $E_{12},E_{13},E_{123}$ on $123$, is
\[
 D_0^3\to D_0^3,\qquad (a,b,c)\mapsto(a+c,b+c,\epsilon c).
\]
When deleting from three indices to two, the degree-one map is the inclusion $\epsilon D_0\hookrightarrow D_0$. For the restriction from four indices to three in the periodic example with a nonzero degree-three term, the source has vanishing $H^2$, so the generator $[(0,0,1)]$ of the cokernel above has no cocycle extension.

\subsection{Deletion fibers for families of normal subgroups}

In this subsection, let $G$ be an arbitrary group, let each $N_j$ be normal, and assume $I=J\sqcup\{i\}$ and $J\ne\varnothing$. Write $p_j:G\to G/N_j$. For each nonempty $S\subseteq I$, let $K_S$ be the image of the joint map $(p_j)_{j\in S}:G\to\prod_{j\in S}G/N_j$, and let $K_S^{(2)}$ be the group of tuples in that product in which any two entries have a common representative. Define the pointed set
$\mathcal H(S)=\{aK_S:a\in K_S^{(2)}\}$ with basepoint $K_S$. The corresponding set in $G/N_i$ with kernels $p_i(N_j)$ is denoted by $\mathcal H_i(J)$.

\begin{theorem}\label{thm:torsor}
Set $B_i=\bigcap_{j\in J}p_i(N_j)$, $P_i=p_i(\bigcap_{j\in J}N_j)$, and $D_i=B_i/P_i$. Let $r$ be induced by deleting the $i$th coordinate. There is an exact sequence of pointed sets
\[
 1\to D_i\to\mathcal H(I)\xrightarrow{r}\mathcal H(J)
 \xrightarrow{\psi_i}\mathcal H_i(J) .
\]
Every nonempty fiber of $r$ is a left principal homogeneous space for $D_i$. If $n=|I|$, then the nilpotency class of $D_i$ is at most $n-2$, and this bound is attained.
\end{theorem}

\begin{proof}
For $a_j=p_j(g_j)$, set $\psi_i([a])=[(p_i(g_j)p_i(N_j))_j]$; applying $p_i$ to a common representative for any pair shows that the projected tuple is pairwise compatible. Changing the choices of $g_j$ leaves the cosets unchanged, and simultaneous right multiplication by $g$ becomes simultaneous right multiplication by $p_i(g)$ in the target. An entry $b$ can be adjoined if and only if $b\in\bigcap_j p_i(g_j)p_i(N_j)$, that is, if and only if $\psi_i([a])$ is the basepoint.

Let $h\in B_i$ act by left multiplication on the new coordinate. This action preserves compatibility and commutes with simultaneous right multiplication. The stabilizer is given by
\[
 \exists g\in\bigcap_{j\in J}N_j,\quad h a_i=a_i p_i(g)
 \ \Longleftrightarrow\ a_i^{-1}h a_i\in P_i
 \ \Longleftrightarrow\ h\in P_i
\]
where the last step uses normality. Within a fiber, simultaneous right multiplication can be used to make the old coordinates agree. Then $a'_ia_i^{-1}\in B_i$, so the action is transitive. Acting on the basepoint gives the injection at the left end.

Use the coordinatewise commutator argument from~\cite[proof of Proposition~3.2(1)]{BHMS}. Order the indices as $J=\{j_1,\ldots,j_{n-1}\}$, and for arbitrary $h_l\in B_i$ choose $x_l\in N_{j_l}$ such that $p_i(x_l)=h_l$. By normality, the left-normed commutators satisfy
\[
 [x_1,\ldots,x_l]\in\bigcap_{a=1}^l N_{j_a}.
\]
Hence $\gamma_{n-1}(B_i)\subseteq P_i$. Here we use the fact that left-normed commutators of length $l$ generate the $l$th term $\gamma_l$ of the lower central series, which follows by induction using $[ab,c]=a[b,c]a^{-1}[a,c]$. This inclusion does not require a finite-index assumption.

For $n\ge3$, choose $n$ distinct evaluation points in a field $k$. Write $\mathrm{UT}_{n-1}(k[t])$ for the group of upper unitriangular matrices over $k[t]$, and set
\[
 G=\{g\in\mathrm{UT}_{n-1}(k[t]): \deg g_{ab}\le b-a\ (a<b)\}.
\]
In the product, the term through $c$ has degree at most $(c-a)+(b-c)=b-a$, and inversion by a finite geometric series preserves this bound. Index the evaluation points by $j\in I$ and let $N_j$ be the kernel of evaluation at the $j$th point. Evaluation is surjective by constant matrices and identifies $p_j$ with the corresponding quotient map. Linear interpolation makes evaluation at any two points surjective onto the direct product. If the evaluations at the remaining $n-1$ points are all the identity, each off-diagonal entry has $n-1$ roots and degree at most $n-2$, so it vanishes identically. Thus $B_i=\mathrm{UT}_{n-1}(k)$ and $P_i=1$, so $D_i\simeq\mathrm{UT}_{n-1}(k)$. With the convention $[x,y]=xyx^{-1}y^{-1}$, it follows from $[1+e_{ab},1+e_{bc}]=1+e_{ac}$ that
\[
 [1+e_{12},1+e_{23},\ldots,1+e_{n-2,n-1}]
     =1+e_{1,n-1}\ne1 .
\]
Here a commutator of length one means the element itself. When $n=2$, the quotient group is trivial.
\end{proof}

\section{Simultaneous realization on diagrams and the square obstruction}\label{sec:square}

Let $\mathcal J$ be a finite category and let $\mathsf V=\mathsf V_{\mathcal J}$. Fix $n\ge2$ indices and set $m=n-1$. Suppose we are given $A\in\mathsf V$ and subdiagrams $A_S\subseteq A$ increasing under inclusion of faces. Let $\mathcal A$ be the face diagram $S\mapsto A_S$ with inclusion maps, and set $C=C_I^\bullet(\mathcal A)$. Let $V_q\in\mathsf V$ and let $f_q:V_q\to H^{q+1}C$ be diagram morphisms for $0\le q<m$.
A realization requires that $G,A,N_i$ all be diagrams and that $A,N_i$ be subdiagrams of $G$, with
$A\cap N_\Sigma(S)=A_S$ and diagram isomorphisms $\theta_q:V_q\to H^q(\bar{\mathcal N})$ such that $\delta_q\theta_q=f_q$. Here $\delta_q$ is the connecting homomorphism of the cochain sequence obtained from the intersection, original and quotient diagrams. All arrows preserve the indices, and the coarse arrangement of the images of the $N_i$ in $G/A$ may be chosen freely.

\begin{proposition}\label{prop:diagram}
Such a realization exists if and only if $f_{m-1}$ is pointwise surjective and there is a derived morphism $a:P\to C$ satisfying
\[
 P\in\mathsf D^{[1,m]}(\mathsf V),\qquad
 \eta_q:V_q\xrightarrow{\sim}H^{q+1}P,\quad H^{q+1}(a)\eta_q=f_q.
\]
\end{proposition}
\begin{proof}
Set $F_S=\bigoplus_{i\in S}N_i$ and $R_S=\ker(F_S\to G/A)$, where the map first sums and then passes to the quotient. The short exact sequence of diagrams
$0\to R_S\to F_S\to\bar N_\Sigma(S)\to0$ gives a short exact sequence of cochain complexes on the faces. The middle complex is acyclic by the contraction on each summand constructed in Section~2. Thus the positive-degree cohomology of $P=C_I^\bullet((R_S)_S)$ is the shifted cohomology of the coarse arrangement, and its degree-zero cohomology vanishes. Summation gives $a$, and lifting cocycles and then summing shows that $H^{q+1}(a)\eta_q=f_q$. Surjectivity in the top degree follows from $H^m(\mathcal N)=0$.

Conversely, represent the derived morphism by $P\leftarrow B\to C$, with the left arrow a quasi-isomorphism. First take $\tau_{\le m} B$, then quotient degree zero by the coboundaries and discard the negative degrees. Since $C^{-1}=0$, the map to $C$ factors through this quotient. Continue to denote the resulting complex by $P$. Apply to $P$ the construction in~\eqref{eq:gen}. Here $P^0$ may be nonzero, but $H^0P=0$ makes $d_P^0$ injective. Hence the support embedding is injective by~\cite[Lemma~3.1]{GII}, and~\cite[Lemma~3.2]{GII} gives the natural quasi-isomorphism in~\eqref{eq:genprop} objectwise. Set
\[
 \widehat M_S=M_S\oplus
 \bigoplus_{\varnothing\ne T\subseteq S,\ T\ne I} A_T,\qquad
 h(E_T(u))=(au)_T,\qquad h|_{A_T}=\text{inclusion}.
\]
The rule for $h$ respects~\eqref{eq:gen}: on the relation for $T$ and $u$, the two sides map to $(d_C(a u))_T$ and $(a(d_Pu))_T$, respectively, which agree because $a$ is a cochain map.
Use the quotient coordinates $M/M_{I\setminus\{i\}}$ for the support embedding of $M$. Set $\widehat F_i=(M/M_{I\setminus\{i\}})\oplus\bigoplus_{i\in T\subsetneq I} A_T$, with a separate copy of $A_T$ for each $i\in T$. Embed each added $A_T$ diagonally in these copies and write $\widehat F_S=\bigoplus_{i\in S}\widehat F_i$ and $\widehat F=\widehat F_I$. The face-coordinate calculation in~\cite[proof of Theorem~1.2]{GII} gives
\[
 \widehat M_I\cap\widehat F_S=\widehat M_S,\qquad h(\widehat M_S)=A_S .
\]
On the full face, the surjectivity of $H^m(a)$ gives $A_I=a^m(P^m)+d_C(C^{m-1})$ in degree $m$, and $d_C(C^{m-1})$ is contained in the sum of the proper-face subspaces already included in $h(\widehat M_I)$. For any arrow $\gamma$ in the diagram, send the generators according to $E_T(u)\mapsto E_T(P(\gamma)u)$ and use $A_T(\gamma)$ on the added summands. These maps preserve relations and supports, and
$h_{\rm tar}\widehat M_I(\gamma)=A(\gamma)h_{\rm src}$. Thus
\[
 G=(A\oplus\widehat F)/\{(-h(v),v):v\in\widehat M_I\},
 \qquad N_i=\im(\widehat F_i\to G)
\]
are defined in the diagram category. The map $A\to G$ given by $a\mapsto[(a,0)]$ is injective, since the graph meets $A\oplus0$ trivially. For $v\in\widehat F_S$, the equality $[(a,0)]=[(0,v)]$ holds exactly when $v\in\widehat M_I$ and $a=h(v)$. Hence $A\cap N_\Sigma(S)=h(\widehat M_S)=A_S$. Put $K_i=\ker(\widehat F_i\to N_i)=\widehat M_{\{i\}}\cap\ker h$. The relation space on $S$ for the maps $\bigoplus_{i\in S}N_i\to G/A$ is $\widehat M_S/\bigoplus_{i\in S}K_i$. The discarded $K_i$ contributes an acyclic complex supported on the faces containing $i$. Likewise, each added $A_T$ contributes an acyclic complex supported on the faces containing $T$, contracted by inserting a vertex outside the proper face $T$. Thus the map of~\eqref{eq:genprop}, followed by passage to the actual relations, is a pointwise quasi-isomorphism. It and the connecting isomorphisms commute with the diagram arrows, giving the required $\theta_q$; summation on the relations induces $a$, so $\delta_q\theta_q=f_q$.
\end{proof}

For $x\in\mathcal J$, write $P_x(y)=k[\Hom_{\mathcal J}(x,y)]$, with each arrow $y\to z$ acting by postcomposition on the basis. For a finite-dimensional vector space $E$, the isomorphism $\Hom_{\mathsf V}(P_x\otimes E,M)\simeq\Hom_k(E,M_x)$ shows that $P_x\otimes E$ is projective. The map $\bigoplus_x P_x\otimes M_x\to M$ sends $[u]\otimes v$ to $M(u)v$ at $y$ for $u:x\to y$; it is surjective since $u=1_y$ gives every element of $M_y$.

\begin{theorem}\label{thm:poset}
For a finite poset $\mathcal J$, the following conditions are equivalent.
\begin{enumerate}
 \item Every interval is a chain.
 \item For every $n\ge2$ and all data in Proposition~\ref{prop:diagram}, pointwise realizability implies realizability on the diagram.
 \item The second condition holds for $n=2$.
\end{enumerate}
\end{theorem}
\begin{proof}
If every interval is a chain, write $x\lessdot y$ for the cover relation. Then there is a projective resolution
\begin{equation}\label{eq:path}
 0\to\bigoplus_{x\lessdot y}P_y\otimes M_x
 \xrightarrow{\partial_1}\bigoplus_xP_x\otimes M_x\to M\to0 .
\end{equation}
At $z$, for each $x\lessdot y\le z$, the image of $v$ has $x$-component $v$ and $y$-component $-M(x\to y)v$. For each $x<z$ there is a unique such $y$. Proceeding in increasing order along a linear extension, we can uniquely eliminate every block except the $z$ block, so the sequence is exact. Use this resolution of $V_q$ to construct a derived morphism $V_q[-q-1]\to C$ inducing $f_q$: lift the map from the zeroth projective term to $Z^{q+1}C$, then lift its composite with $\partial_1$ along the surjection $C^q\twoheadrightarrow\im(d_C:C^q\to C^{q+1})$, since that composite induces zero in $H^{q+1}C$. Take the direct sum of all these lifts. Pointwise realizability ensures surjectivity in the highest degree, so the second condition follows from Proposition~\ref{prop:diagram}.

The second condition implies the third. If an interval $[x,z]$ contains incomparable elements $a,b$, set
\[
 A=A_{12}=P_x,\qquad A_1=P_a,\quad A_2=P_b,\qquad
 V_0=P_x/(P_a+P_b),\quad f_0:V_0\xrightarrow{\sim}H^1C .
\]
Choosing sections in the vector spaces at each object gives pointwise realizations. If there were a realization on the diagram, take at $x$ the element of the intersection of the coarse kernels corresponding to $1\in V_0(x)$ and lift it to $s\in N_1(x)$ and $t\in N_2(x)$, respectively. Then $t-s\in A(x)$ represents the connecting image $f_0(x)(1)$ and is therefore nonzero. At $a$ we have $V_0(a)=0$, so the common coarse class vanishes there. The image of $t$ therefore lies in $N_2(a)\cap A(a)=A_2(a)=0$. Likewise, the image of $s$ at $b$ is zero. Denote the structure maps by $G_{ij}:G(i)\to G(j)$. Then
\[
 G_{xz}(t-s)=G_{az}G_{xa}(t)-G_{bz}G_{xb}(s)=0 .
\]
This contradicts the fact that $A(x)\to A(z)$ is the identity.
\end{proof}

\subsection{Degree-two extensions of commutative squares}

Denote the four edges of the square by $h:x\to y$, $p:x\to b$, $q:y\to z$, and $\ell:b\to z$, with $qh=\ell p$. For a square $M$, set
\[
 \mathsf K(M)=\ker(h_M,p_M),\qquad
 \mathsf Q(M)=M_z/(q_M M_y+\ell_M M_b).
\]
Here $\mathsf Q$ denotes the cokernel at the terminal vertex, while the quotient diagram functor used earlier is denoted by $\mathcal Q$. Given a square of complexes $C$ and a class $[c]\in\mathsf K(H^tC)$, choose a cocycle representative $c\in Z^tC_x$ and cochains $u\in C_y^{t-1}$ and $v\in C_b^{t-1}$ satisfying $du=hc$ and $dv=pc$. Define
\begin{equation}\label{eq:theta}
 \Theta_t(C):\mathsf K(H^tC)\to\mathsf Q(H^{t-1}C),\qquad
 [c]\longmapsto[qu-\ell v]\bmod(q_*H^{t-1}C_y+\ell_*H^{t-1}C_b).
\end{equation}
$d(qu-\ell v)=0$. Choosing different preimages only adds terms in the denominator. If $c$ is replaced by $c+dw$, we may take $u+hw,v+pw$, leaving the difference unchanged. Thus $\Theta_t$ is well defined and natural with respect to maps of squares, and in particular is invariant under pointwise quasi-isomorphisms.

\begin{lemma}\label{lem:square}
In the category of representations of the square, there is a natural isomorphism, and the higher groups vanish:
\[
 \Ext^2_{\mathsf V}(M,N)\simeq
 \Hom_k(\mathsf K(M),\mathsf Q(N)),\qquad
 \Ext^j_{\mathsf V}(M,N)=0\quad(j>2).
\]
Given $g:M\to H^tC$, there exists a derived morphism inducing $g$, of the form $M[-t]\to C$, if and only if $\Theta_t(C)\mathsf K(g)=0$.
\end{lemma}

\begin{proof}
Take the two direct sums in~\eqref{eq:path} to be $L_1,L_0$, use the order $h,p,q,\ell$ in $L_1$, and add $L_2=P_z\otimes M_x$. At $z$,
\[
 \begin{aligned}
 \partial_1(a,c,d,e)&=(a+c,d-ha,e-pc,-qd-\ell e),\\
 \partial_2(a)&=(a,-a,ha,-pa).
 \end{aligned}
\]
The first three components give $\ker\partial_1=\im\partial_2$, and the last component vanishes by commutativity. Eliminating the first three blocks along $h,q,\ell$ leaves the $z$ block. At the other vertices, exactness follows from the computation in~\eqref{eq:path}. Since $\partial_2$ is injective by its first component at $z$ and $L_2$ vanishes elsewhere, the augmented sequence $0\to L_2\to L_1\to L_0\to M\to0$ is a projective resolution of $M$.

After applying $\Hom_{\mathsf V}(-,N)$, the image of the last differential consists of the following maps, with $a:M_x\to N_y$, $c:M_x\to N_b$, $d:M_y\to N_z$, and $e:M_b\to N_z$:
\[
 q_N a-\ell_N c+d h_M-e p_M:M_x\to N_z .
\]
The first two terms range over all maps with image in $q_NN_y+\ell_NN_b$, and the last two range over all maps that vanish on $\mathsf K(M)$. The latter maps are obtained by factoring through the image of $(h_M,p_M)$ and then extending linearly. Restriction to the common kernel followed by projection to the terminal cokernel is surjective, by linear lifting and extension. A map in its kernel restricts to a map into $q_NN_y+\ell_NN_b$ and differs from an extension with that image by a map vanishing on $\mathsf K(M)$. Thus its kernel is exactly the image of the last differential, giving the stated isomorphism.

Place $L_j$ in degree $t-j$. Choose $b_0:L_0\to Z^t C$ lifting $g$, then choose a lift satisfying $db_1=b_0\partial_1$. Finally, we require $db_2=b_1\partial_2$. We can change $b_1$ by adding any map into the cocycles. If we replace $b_0$ by $b_0+ds$, we may replace $b_1$ by $b_1+s\partial_1$. The map $b_1\partial_2$ takes values in cocycles. Its induced map $L_2\to H^{t-1}C$ can be made zero by changing $b_1$ exactly when its class in $\Ext^2_{\mathsf V}(M,H^{t-1}C)$ vanishes: projectivity of $L_1$ lifts any correction into the cocycles. Projectivity of $L_2$ then gives $b_2$ by lifting along the differential. For $w\in\mathsf K(M)$, we have $\partial_2w=(w,-w,0,0)$. If $c$ is the representative given by $b_0$ for $g_x(w)$, then $b_1$ gives $du=h_Cc$ and $dv=p_Cc$ on the first two edges. Hence
\[
 [b_1\partial_2(w)]=[q_Cu-\ell_Cv]\quad\text{in }\mathsf Q(H^{t-1}C).
\]
Thus this class corresponds to $\Theta_t(C)\mathsf K(g)$.
\end{proof}

\begin{theorem}\label{thm:square}
Let $W_t$ be squares with morphisms $g_t:W_t\to H^t C$ for $1\le t\le m$, and set $W_0=0,g_0=0$. There is an object with cohomology $W_t$ in the corresponding degrees and zero cohomology in all other degrees, denoted by $P$, together with a derived morphism inducing all the maps $g_t$, of the form $P\to C$, if and only if
\begin{equation}\label{eq:square}
 \im\bigl(\Theta_t(C)\mathsf K(g_t)\bigr)
 \subseteq\im\mathsf Q(g_{t-1})\qquad(1\le t\le m).
\end{equation}
For the data of Proposition~\ref{prop:diagram}, take $W_t=V_{t-1}$ and $g_t=f_{t-1}$. With the additional requirement that $g_m$ be pointwise surjective, this gives a necessary and sufficient condition for simultaneous realization on the square.
\end{theorem}

\begin{proof}
Naturality gives $\Theta_t(C)\mathsf K(g_t)=\mathsf Q(g_{t-1})\Theta_t(P)$. Conversely, suppose $a:L\to C$ already realizes all degrees below $t$ and that $H^jL=0$ holds for $j\ge t$. Take $Y=\Cone(a)$ and $\iota:C\to Y$. Then
\[
 H^t C\xrightarrow{\sim} H^t Y,\quad
 H^{t-1}Y=\coker g_{t-1},\quad
 \ker\mathsf Q(H^{t-1}\iota)=\im\mathsf Q(g_{t-1}).
\]
The last equality follows by first quotienting at the terminal vertex by the images of the two incoming edges and then quotienting by the image of $g_{t-1,z}$. By~\eqref{eq:square} and naturality,
$\Theta_t(Y)\mathsf K(H^t(\iota)g_t)=0$. Lemma~\ref{lem:square} gives a lift $u_t:W_t[-t]\to Y$ of $H^t(\iota)g_t$. For the lifting step of~\cite[Theorem~4.2]{GII}, form the homotopy pullback using cochain representatives. Take $P_t=\Cone((\iota,-u_t):C\oplus W_t[-t]\to Y)[-1]$ and use the projection $P_t\to C$. The projection to $W_t[-t]$ gives a triangle $L\to P_t\to W_t[-t]\to L[1]$, in which the composite $L\to P_t\to C$ is $a$. Thus the lower cohomology and its maps to $H^*C$ are unchanged, while $H^tP_t\simeq W_t$. The composites of the two projections with $\iota$ and $u_t$ agree, so, since $H^t(\iota)$ is an isomorphism, $P_t\to C$ induces $g_t$ in degree $t$. The result follows by induction starting from $L=0$.
\end{proof}

For example, at $x$ take $k[-1]$, at each of $y,b$ take $k\xrightarrow{1}k$ from degree zero to degree one, and at $z$ take $k[0]$. Both edges out of $x$ are identities in degree one, and the two edges entering $z$ are given by $\lambda,\mu$ in degree zero. Then $\Theta_1=\lambda-\mu$. The only nonzero cohomology objects are $H^1=S_x,H^0=S_z$, where $S_v$ is supported at $v$ and takes the value $k$ there. By Lemma~\ref{lem:square}, $\Ext^2(S_x,S_z)=k$, and the truncation class vanishes if and only if $1_{S_x}$ lifts, that is, if and only if $\lambda=\mu$. If the markings are forgotten, there are exactly two orbits: zero and nonzero. Taking the square to be $2^{\{d\}}\times\mathbf 2$, Corollary~\ref{cor:kappa} shows that both orbits are realized using three fixed indices, one deletable index, and a single quotient operation.

\section{Simultaneous realization of actual deletion squares}\label{sec:actual}

For a short exact sequence $0\to C\to E\to B\to0$ of squares of complexes, let $\delta_j:H^jB\to H^{j+1}C$ denote the connecting homomorphism. Then
\begin{equation}\label{eq:anti}
 \Theta_t(C)\mathsf K(\delta_{t-1})
 =-\mathsf Q(\delta_{t-2})\Theta_{t-1}(B).
\end{equation}
Indeed, let $b_0\in Z^{t-1}B_x$ represent a class in the common kernel, with $du_0=hb_0$ and $dv_0=pb_0$. In $E$, choose lifts $\widetilde b,\widetilde u,\widetilde v$ of these three elements. Setting $c=d\widetilde b$, we may take
\[
 u=h\widetilde b-d\widetilde u,\qquad
 v=p\widetilde b-d\widetilde v,\qquad
 qu-\ell v=-d(q\widetilde u-\ell\widetilde v).
\]
The cochain $c$ lies in $C_x$ and represents $\delta_{t-1}[b_0]$. The cochains $u,v$ project to zero in $B$ and hence belong to $C$, with $du=hc$ and $dv=pc$. Since $q\widetilde u-\ell\widetilde v$ lifts the cocycle $qu_0-\ell v_0$ in $B_z$, the last identity gives~\eqref{eq:anti} after passage to the terminal cokernel.

\subsection{Two deletions of the same index}

Given $W\xrightarrow{g}U\xrightarrow{f}V$, use the indices $1234$ in the top row and obtain the bottom row by actually deleting $3$. The coefficient spaces in the left and right columns are $U,V$, respectively, and the horizontal map on coefficients is $f$. Set
\begin{equation}\label{eq:four}
 A_S=\begin{cases}U,&4\in S\ \text{or }123\subseteq S,\\0,&\text{otherwise},\end{cases}
 \qquad
 A'_S=\begin{cases}V,&4\in S\ \text{or }12\subseteq S,\\0,&\text{otherwise}.\end{cases}
\end{equation}
Write $C$ for the square of coefficient complexes and $B$ for the square of kernel complexes for the images of the indexed kernels in the source quotients. Require that $B$ have no cohomology except for $H^1B_x=W$, identify the cohomology at $x$ via the $123$ component as $H^2C_x=U$, and prescribe $\delta_1=g$.

\begin{theorem}\label{thm:fg}
There exist two arrangements and a single horizontal linear map satisfying the conditions above if and only if $fg=0$. If the realizations at the endpoints can be chosen independently for each edge, then each of the four edges can always be realized separately.
\end{theorem}
\begin{proof}
At each corner of $C$, restrict to the indices other than $4$. The kernel of this restriction is a shifted augmented constant complex on the remaining indices, so the restriction is a quasi-isomorphism. The remaining nonzero terms are
\[
 C_x^2=U_{123},\qquad C_y^1=V_{12}\xrightarrow{1} C_y^2=V_{123},
 \qquad C_z^1=V_{12}.
\]
Write $[S]u$ for the cochain supported only at $S$ with value $u$. In the original square, take $c=[123]u+[124]u$. Then
\[
 dc=0,\qquad hc=d([12]f(u)),\qquad pc=d([24]u).
\]
The difference at the endpoint is $[12]f(u)-[24]f(u)$; after deleting $4$, it corresponds to $f(u)$, so $\Theta_2(C)=f$. From $H^0B=0$ and~\eqref{eq:anti} we obtain $fg=0$.

For any space $L$, take $G=L^3$ and $A=\operatorname{diag}L$. Let the first three kernels be the coordinate subspaces $e_iL$ and take the fourth kernel to be either $G$ or $A$. Both choices give the left column of~\eqref{eq:four}. If $N_4=A$, the fourth kernel in the quotient is zero, and inserting vertex $4$ contracts the complex on the quotient. If $N_4=G$, then modulo $A$ any two of the first three kernels are complementary, and the fourth kernel is the entire quotient. Deleting $4$ gives a quasi-isomorphism because the restriction kernel is a shifted augmented constant complex with value $G/A$. The cochain groups for the first three kernels have dimensions $3l,6l,2l$, where $l=\dim L$. The degree-zero differential is injective because the three kernels have zero common intersection, and the degree-one differential is surjective because each pair spans $G/A$. Thus cohomology is concentrated in degree one, with dimension $l$. After further deleting $3$, the complex for the two complementary kernels is exact.

For $N_4=G$, the connecting homomorphism at the upper left corner can be computed directly. For $t\in L$, take
\[
 \begin{aligned}
 y_{12}&=e_1t,& y_{13}&=-e_3t,& y_{23}&=e_2t,\\
 y_{14}&=0,& y_{24}&=-e_1t,& y_{34}&=-(e_1+e_2)t .
 \end{aligned}
\]
Then $dy=[123](t,t,t)-[134](t,t,t)$, so $\bar y$ is closed and $\delta_1[\bar y]=t$. This gives the identification $L\simeq H^1B_x$.

For the right column, take $G'=V^2$ and $A'=\operatorname{diag}V$, and set
\[
 N'_1=V\oplus0,\quad N'_2=0\oplus V,\quad N'_3=0,\quad N'_4=A'.
\]
This arrangement has the prescribed intersections in the right column, and its fourth kernel in the quotient is zero. For $s:L\to V$, the map $\phi_s(a,b,c)=(s(a),s(b))$ preserves the first three kernels and induces $s$ on the diagonal. When $N_4=A$, it also preserves the fourth kernel; when $N_4=G$, preserving the fourth kernel is equivalent to $s=0$.

Suppose $fg=0$. Choose $W=W_0\oplus W_1$ with $W_0=\ker g$, and $U=U_1\oplus U_2$ with $U_1=gW_1$. Form the left column as the direct sum of the following three arrangements.
\begin{enumerate}
 \item Take $L=U_1,N_4=G$. Use $g|_{W_1}:W_1\xrightarrow{\sim}U_1$ and the identification above to identify $W_1$ with the first cohomology of this summand, and take the horizontal map to be zero since $f(U_1)=0$.
 \item Take $L=U_2,N_4=A$ and use $\phi_{f|_{U_2}}$ as the horizontal map.
 \item First quotient the arrangement for $L=W_0,N_4=G$ by the diagonal. Use the resulting quotient arrangement as this summand of the left column, prescribe the zero coefficient space, and take the horizontal map to be zero. This summand contributes $W_0$, and its connecting homomorphism is zero.
\end{enumerate}
Taking sums, intersections, and quotients summand by summand gives the prescribed data. The same horizontal linear map induces both horizontal arrows, and the square with the two deletion projections for $3$ commutes strictly.

To realize the two vertical edges separately, use the left and right columns above, respectively, without assuming $fg=0$. To realize the top edge separately, take $N'_4=G'$ instead. The upper right corner is still exact because the third kernel is zero, and the corresponding $\phi_s$ can be used for each of the first two summands. For the bottom edge, it suffices to take $L=U,N_4=A$ and the restriction of the original right column to $124$, and to use $\phi_f$.
\end{proof}

\subsection{Arrangements with the same cohomology on subfamilies that are not isomorphic after localization}

Take $J=\{1,2,3\}$ and $D=\{a,b\}$, and consider only the original kernels. Let $H=k^2$,
$L_1=ke_1,L_2=ke_2,L_3=k(e_1+e_2)$, and let $B=k^3$ have basis $b_1,b_2,b_3$. Take the following two sets of data
\[
\begin{array}{c|ccc}
 &U&P\subseteq U&N_i\ (1\le i\le3)\\ \hline
 X&H&H&L_i\\
 X'&H\oplus B&0\oplus\ker(B\xrightarrow{\sum}k)&L_i\oplus kb_i .
\end{array}
\]
Place the fixed kernels in the first summand of $G=U\oplus P$, and take
\[
 N_a=\{(0,v):v\in P\},\qquad N_b=\{(v,-v):v\in P\}.
\]
When we quotient by $N_a$ or $N_b$ alone, $U$ still embeds in the quotient. Quotienting by both gives $U/P$, which is zero for $X$, while for $X'$ it is $H\oplus k$, with three kernels given by $L_i\oplus k$.

The quotient-diagram positions $\varnothing,\{a\},\{b\}$ can all be represented by $k[-1]$, with identity maps from $\varnothing$ to the two singleton positions. For $X'$, the independent coordinates $kb_i$ at the first three positions give exact direct summands, so inclusion of the plane part gives a pointwise quasi-isomorphism. The last position is zero for $X$, whereas for $X'$ it is $k[-1]\oplus k[0]$, with both incoming arrows given by inclusion into the first summand. These models give pointwise quasi-isomorphisms to the strict quotient diagrams: use the same degree-one plane cocycle at the first three positions and in the plane summand of the last position for $X'$, and use the diagonal degree-zero cocycle in the constant $k$ summand at that last position. The plane cocycle maps to zero at the last position for $X$. Thus~\eqref{eq:tot} reduces, when both indices are retained, to the following complexes, respectively
\[
 \begin{aligned}
 X:\quad &k\longrightarrow k^2,\qquad t\longmapsto(t,t),\\
 X':\quad &k\longrightarrow k^2\oplus k\longrightarrow k,\qquad
 t\longmapsto(t,t,0),\quad (x,y,z)\longmapsto y-x .
 \end{aligned}
\]
Both rows start in degree one. Thus on $J$ the only nonzero cohomology is $H^1=k$; adding either deletable index gives an exact complex, and adding both leaves only $H^2=k$. All cohomology maps for strict deletions between these subfamilies retaining $J$ are zero, but the complexes at the terminal position of the quotient diagrams are not isomorphic in the derived category. By Theorem~\ref{thm:quot}, the two arrangements are not isomorphic in the localization.

This difference can also be detected using cochains of the original arrangements. Use the order $a,b,1,2,3$ and take the path that deletes $b$ first to be $x\to y\to z$. On $J$, set $c_{12}=0,c_{13}=c_{23}=e_1$. If $c=du$, then $u_1=u_2=0$ and hence $u_3=e_1\notin L_3$, so $[c]\ne0$. In $X$, set $w_{aij}=c_{ij}$ and $w_{ab3}=e_1$, with all other components zero. Writing $z_i=w_{abi}$, we have
\[
 (dw)_{a123}=-dc=0,\qquad
 (dw)_{abij}=-c_{ij}+z_j-z_i=0 .
\]
Deleting $b$ gives the differential of the cochain obtained by extending $c$ by zero on faces containing $a$, while deleting $a$ gives the zero cochain. Thus $\Theta_2[w]=[c]$.

In $X'$, set $w'_{abi}=b_1$, with all other components zero. Since $b_1-b_i\in P$, this assignment is well defined. The three values agree, so the cochain is closed, and both deletions give zero cochains directly. Hence $\Theta_2[w']=0$. If $w'=dy$, use the quotient maps $p_a,p_b:G\to U$ identifying $G/N_a$ and $G/N_b$ with $U$, respectively, and set
\[
 p_a(u,v)=u,\qquad p_b(u,v)=u+v,\qquad
 s_i=p_a(y_{ai}),\quad t_i=p_b(y_{bi}).
\]
From $w'_{aij}=w'_{bij}=0$ we obtain $s_j-s_i=y_{ij}=t_j-t_i$. Thus $s_i-t_i$ has a common value lying in $\bigcap_iN_i=0$. In $U/P$, the maps $p_a$ and $p_b$ agree and $y_{ab}$ has zero image. Thus projecting $w'_{abi}=y_{bi}-y_{ai}+y_{ab}$ gives $b_1+P=t_i-s_i+P=0$, contradicting the fact that the coordinates of $b_1$ sum to one. Hence $[w']\ne0$.

The accompanying script \texttt{verify\_III.py} constructs the kernel complexes and deletion maps in both examples over $\mathbf F_2$, $\mathbf F_3$ and $\mathbf F_5$. It computes the corner cohomology and checks the values of $\Theta_2$ on the indicated generators.

\section{Adding a fixed kernel and the bounded derived category}\label{sec:cone}

Add a fixed kernel $M$ as the first entry of any arrangement. If $C$ is the original kernel complex, $C'$ is the kernel complex after quotienting by $M$, and $a:C\to C'$ is the quotient map, then Lemma~\ref{lem:tot} gives a natural quasi-isomorphism from the enlarged kernel complex to the following one-direction total complex, together with the indicated cone comparison:
\begin{equation}\label{eq:one}
 C^q\oplus(C')^{q-1},\quad d(u,v)=(d_Cu,au-d_{C'}v),\qquad
 (u,v)\longmapsto(-v,u)\in\Cone(a)[-1]^q .
\end{equation}
The last arrow is an isomorphism of complexes. Applying this formula at each position of the quotient diagram gives a comparison that commutes with all structure maps.

\begin{theorem}\label{thm:fibermap}
Given a morphism $f:X\to Y$ in $\mathsf X_{J,D}$ before localization, one can naturally construct an arrangement with $r+1$ fixed labels, denoted by $F(f)$, such that
\[
 \mathcal E_{r+1}F(f)\simeq\Cone(\mathcal E_r f)[-1].
\]
The construction is natural with respect to strictly commutative squares of actual morphisms of arrangements. The result also holds for single-layer arrangements, with no specified subspace $A$.
\end{theorem}

\begin{proof}
Treat $A$ as an additional deletable kernel and let $I$ denote the set of all old labels. Take
\[
 V=G_X\oplus\bigoplus_{i\in I}N_i^Y,\qquad
 p:V\to G_Y,\quad p(x,(y_i))=f(x)+\sum_i y_i,\qquad
 M_i=N_i^X\oplus e_iN_i^Y,
\]
where $e_i$ is the coordinate embedding. Denote this arrangement by $\widehat X_f$ and add $M_*=\ker p$ to obtain $F(f)$. For any deletable subset $T$,
\[
 H_V=\sum_{i\in T}M_i=N_\Sigma^X(T)\oplus\bigoplus_{i\in T}e_iN_i^Y,
 \qquad p(H_V)=N_\Sigma^Y(T) .
\]
After quotienting by $H_V$, each fixed kernel gains only an independent coordinate $e_jN_j^Y$. At each quotient position these coordinates give contractible direct summands of the kernel complex, so the inclusion $X\to\widehat X_f$ given by $x\mapsto(x,0)$ is a weak equivalence. On the other hand,
\[
 p^{-1}(N_\Sigma^Y(T))/H_V=(\ker p+H_V)/H_V .
\]
Indeed, if $p(v)\in N_\Sigma^Y(T)$, choose $w\in H_V$ such that $p(w)=p(v)$. Then $v-w\in\ker p$. Quotienting further by the image of the new kernel at this position gives a space that embeds in $G_Y/N_\Sigma^Y(T)$ and, since $p(M_j)=N_j^Y$, contains the images of all the target fixed kernels. Restricting to the sum of the fixed kernels gives a natural isomorphism with the corresponding position in the target.

By~\eqref{eq:one}, $\mathcal E_{r+1}F(f)$ is naturally quasi-isomorphic to the homotopy fiber of $\mathcal E_r p$. Since $p|_{G_X}=f$, this homotopy fiber is quasi-isomorphic to that of $\mathcal E_r f$. For a strictly commutative square $bf=f'a$ with $f':X'\to Y'$, $a:X\to X'$ and $b:Y\to Y'$, the map $g=a\oplus\bigoplus_i b|_{N_i^Y}$ satisfies $p'g=bp$ and hence sends $\ker p$ into $\ker p'$, giving the asserted naturality.
\end{proof}

Write $\mathcal C_r=\mathsf X_{J,D}[W^{-1}]$ and enlarge the sets of fixed labels successively by inclusion. Let $I_r$ denote the operation of adding the whole space as a kernel, and set $\Sigma_r X=F(0\to X)$. By~\eqref{eq:one} and Theorem~\ref{thm:fibermap},
\[
 \mathcal E_{r+1}I_r\simeq\mathcal E_r,\qquad
 \mathcal E_{r+1}\Sigma_r\simeq\mathcal E_r[-1].
\]
The comparisons show that both constructions preserve weak equivalences and hence descend to the localizations. Under the localization equivalences they correspond respectively to the inclusion of a full subcategory and to the shift $[-1]$ with its image in the next full subcategory, so both are fully faithful. For example, start with the arrangement on $L$ consisting of two fixed kernels, both equal to $L$. Applying $\Sigma_2$ gives the two coordinate axes and the antidiagonal in $L^2$, with cohomology $L$ in degree one and zero in all other degrees. Adding a zero kernel directly in the original space instead gives an exact complex by~\eqref{eq:one}.

\begin{corollary}\label{cor:stabilize}
Using the transition functors $I_{2n+3}\Sigma_{2n+2}:\mathcal C_{2n+2}\to\mathcal C_{2n+4}$ for $n\ge0$, move objects to a common stage to compute morphisms. The resulting category is equivalent to $\mathsf D^b(\mathsf E)$.
\end{corollary}
\begin{proof}
Stage $n$ is identified via $\mathcal E_{2n+2}[n]$ with $\mathsf D^{[-n,n]}(\mathsf E)$, and the transition functor becomes an inclusion. For two objects, choose a stage no earlier than either of their stages. By full faithfulness, the morphism set at any later stage is canonically in bijection with the one at the chosen stage, and these bijections are compatible with composition. Every bounded complex lies in some $[-n,n]$, so the resulting functor is essentially surjective.
\end{proof}

Between adjacent stages, using $I$ twice or $\Sigma$ twice instead gives $[1]$ and $[-1]$, respectively, after the shifts above. For an actual arrow $f$ at a given stage, first forming $F(f)$ and then adding the whole space as a kernel represents the cone of its derived map under the shifted identification at the next stage.

\begin{example}[Four labeled lines]
Set $\mathbf P(0)=\varnothing$ by convention. In projective space with fixed coordinates, intersections and sums of subspaces satisfy
\[
 \mathbf P\bigl(N_\cap(S)\bigr)
     =\bigcap_{i\in S}\mathbf P(N_i),\qquad
 \mathbf P(N_\Sigma(S))=\langle\mathbf P(N_i):i\in S\rangle .
\]
Each subspace is recovered by adjoining the zero vector to the union of its lines. Nonzero scalar multiples of a linear map induce the same projective map on the complement of the projectivized kernel but can act differently on the kernel complex.

In $k^2$ take the lines $ke_1,ke_2,k(e_1+e_2),k(e_1+\lambda e_2)$, with $\lambda\notin\{0,1\}$. An invertible map preserving the first three lines must be scalar, so label-preserving isomorphisms preserve $\lambda$. The sum of any two kernels is the whole space, so in degrees one and higher the terms and differentials of the complex agree with those of the constant diagram. The degree-zero differential is injective, and
\[
 \dim H^1=(4\cdot2-2)-4=2,\qquad H^q=0\quad(q\ne1).
\]
In the localization for the indexing category with one object and only its identity morphism, all these arrangements are isomorphic to a realization of the same derived object $k^2[-1]$. For example, over $\mathbf F_5$ one may take $\lambda=2,3$.
\end{example}

\section{Sheaves on the Boolean lattice and multigraded computations}\label{sec:koszul}

Let $V$ be a finite ordered set. The points here are subsets of the index set, including the empty set. Unlike the subspace order in Section~\ref{sec:main}, this partial order records compatibility among the quotient operations. Take $V=D$ when considering only the original arrangement. When retaining $A$, take $V=D\sqcup\{\alpha\}$, with $N_\alpha=A$. Equip $2^V$ with the upper-set topology. For a covariant diagram $M$, set
\[
 \mathcal F_M(O)=
 \{(x_T)_{T\in O}:x_T\in M_T,\ 
     \rho_{T,T'}x_T=x_{T'}\ \text{if }T\subseteq T'\text{ and }T,T'\in O\}.
\]
Compatible families glue uniquely pointwise. For $U_T=\{T':T\subseteq T'\}$, evaluation at the least element gives
$\mathcal F_M(U_T)=M_T$. Conversely, taking sections of a sheaf on these minimal open neighborhoods, with the restriction maps between them, recovers the diagram. Compatibility on the intersection $U_T\cap U_R=U_{T\cup R}$ is precisely the gluing condition. This equivalence is exact on stalks, and $\Gamma(2^V,\mathcal F_M)=M_\varnothing$. For sheaves on finite posets and their derived categories, see~\cite[Sections~2.2 and~2.6]{Lad}.

Let $S=k[x_i\mid i\in V]$ with the standard $\mathbb N^V$ grading. A finitely generated $\mathbb N^V$-graded $S$-module $\mathcal M$ is called squarefree if, whenever $a_i>0$, multiplication by $x_i$ is an isomorphism $\mathcal M_{\mathbf a}\to\mathcal M_{\mathbf a+\mathbf e_i}$. Using the equivalence between squarefree modules and representations of the Boolean lattice~\cite[Proposition~2.2]{Yan}, set
\begin{equation}\label{eq:sqfree}
 \mathcal M_{\mathbf a}=M_{\operatorname{supp}\mathbf a},\qquad
 x_i m=\rho_{T,T\cup\{i\}}m,\qquad T=\operatorname{supp}\mathbf a.
\end{equation}
The commutative squares ensure that the variables commute, and a finite collection of bases in squarefree degrees generates the entire module. The inverse functor takes the degree-$\mathbf1_T$ component; invertible multiplication by the variables in the support recovers all degrees, independently of the order. Both functors are exact, so they can be applied termwise to complexes.

\begin{theorem}\label{thm:koszul}
Let $M^\bullet$ be the diagram of complexes of the fixed kernels over all quotients, and let $\mathcal M^\bullet$ be the complex of squarefree modules given by~\eqref{eq:sqfree}. For each $W\subseteq D$ there is a natural isomorphism
\begin{equation}\label{eq:tor}
 H^q C_{J\cup W}(\mathcal N)
 \simeq H^{q-|W|}(k\otimes_S^{\mathbf L}\mathcal M^\bullet)_{\mathbf1_W}.
\end{equation}
If $A$ is retained, there is also an isomorphism
\begin{equation}\label{eq:tora}
 H^q C_{J\cup W}(\mathcal A)
 \simeq H^{q-|W|-1}(k\otimes_S^{\mathbf L}\mathcal M^\bullet)_{\mathbf1_{W\cup\{\alpha\}}}.
\end{equation}
\end{theorem}
\begin{proof}
Compute using the Koszul resolution $K^{-p}=\bigoplus_{|R|=p} S e_R$, where $\deg e_R=\mathbf1_R$. In multidegree $\mathbf1_W$, only $R\subseteq W$ contributes. For such $R$, put $T=W\setminus R$; an element $e_R\otimes m$ with $m\in M_T^j$ has cohomological degree $j-|R|=j+|T|-|W|$. The tensor product differential is
\[
 d(e_R\otimes m)=
 \sum_{i\in R}(-1)^{\nu_R(i)}e_{R\setminus\{i\}}\otimes x_i m
 +(-1)^{|R|}e_R\otimes d_Mm .
\]
Send an element $m\in M_T^j$ of the total complex in~\eqref{eq:tdiff} to $s(T,j)e_R\otimes m$, where
\[
 s(T,j)=(-1)^{\sum_{i\in T}\nu_W(i)+j|W|}.
\]
Comparing the original differentials in the two complexes and using $\nu_R(i)+\nu_T(i)=\nu_W(i)$ and $|R|+|T|=|W|$ gives
\[
 \begin{aligned}
 s(T\cup\{i\},j)(-1)^{\nu_T(i)}&=s(T,j)(-1)^{\nu_R(i)},\\
 s(T,j+1)(-1)^{|T|}&=s(T,j)(-1)^{|R|}.
 \end{aligned}
\]
Thus cocycles and coboundaries correspond, respectively, in degrees that differ by $|W|$. Together with Lemma~\ref{lem:tot}, this gives~\eqref{eq:tor}. With $A$ as the added kernel, equation~\eqref{eq:one} gives the homotopy fiber of the map from the original kernel complex to the kernel complex on the quotient. This map is degreewise surjective, and by~\eqref{eq:triple} its kernel is $C_{J\cup W}(\mathcal A)$. Taking $D\sqcup\{\alpha\}$ as the set of deletable indices and applying the formula just proved to $W\cup\{\alpha\}$ gives~\eqref{eq:tora}.
\end{proof}

If $M^\bullet$ has cohomology only in degree zero, denote the squarefree module corresponding to the diagram $H^0(M^\bullet)$ by $\mathcal M$. Then
\[
 \dim_k H^q C_{J\cup W}(\mathcal N)
 =\beta_{|W|-q,\mathbf1_W}(\mathcal M),\qquad
 \beta_{p,\mathbf a}=\dim_k\Tor_p^S(k,\mathcal M)_{\mathbf a}.
\]
Terms with negative indices are taken to be zero. In multidegree $\mathbf a$ of $K^\bullet\otimes_S\mathcal M$, if $a_i\ge2$, define on the summands with $i\notin R$
\[
 h(e_R\otimes m)=(-1)^{\nu_R(i)}e_{R\cup\{i\}}\otimes x_i^{-1}m,
\]
and set the map to zero on the remaining summands. Here $x_i^{-1}$ is the inverse map between adjacent homogeneous components; it exists because $a_i-1>0$. The other variables commute with this inverse map. Deleting $i$ gives the identity, and the other terms cancel in pairs, so $dh+hd=1$. Thus, under the degree-zero cohomology hypothesis, equation~\eqref{eq:tor} gives all the multigraded Betti numbers in the single-layer case $V=D$.

\begin{example}
Take $G=k^l$ and $t=e_1+\cdots+e_l$, with both fixed kernels equal to $kt$ and with the deletable kernels given by the individual $ke_i$. The image $t+N_\Sigma(T)$ is nonzero precisely when $T\subsetneq\{1,\ldots,l\}$, so the degree-zero cohomology of the quotient diagram corresponds to $S/(x_1\cdots x_l)$. When $l=2$, the Koszul tensor product complex in multidegree $(1,1)$ is
\[
 k(e_{12}\otimes1)\longrightarrow
 k(e_1\otimes x_2)\oplus k(e_2\otimes x_1),\qquad e_{12}\otimes1\longmapsto(-1,1).
\]
The degree minus one cohomology is $k$, and for the original arrangement we have $H^1=k$. After deleting the duplicate kernel, use $x-y,y,x$ as the observation maps in that order. The discrepancy is the third value minus the sum of the first two.
When $l=3$, the total complex is
\[
 k\longrightarrow k^3\longrightarrow k^3,\qquad
 u\mapsto(u,u,u),\qquad(a,b,c)\mapsto(b-a,c-a,c-b).
\]
The image of the last map is characterized by $v_{12}-v_{13}+v_{23}=0$, so the only nonzero cohomology is $H^2=k$.
\end{example}

More generally, for any $t\ne0$ and any family of deletable subspaces, again take the two fixed kernels to be the same, namely $kt$. Then
$\mathcal K=\{T\subseteq D:t\notin N_\Sigma(T)\}$ is downward closed. The quotient diagram of kernel complexes is naturally quasi-isomorphic to its degree-zero cohomology diagram, which is constant with value $k$ on $\mathcal K$ via the image of $t$ and is zero elsewhere. By the total complex comparison, replacing it by its degree-zero cohomology diagram preserves the quasi-isomorphism type of $\mathcal T_W$. In this model, by~\eqref{eq:tdiff}, the nonzero terms in $\mathcal T_W$ of degree $|T|$ correspond to faces of the induced subcomplex $\mathcal K|_W$ in dimension $|T|-1$, and the empty face provides the augmentation term. Thus
\[
 H^q C_{J\cup W}(\mathcal N)\simeq
 \widetilde H^{q-1}(\mathcal K|_W;k).
\]


\end{document}